\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Skander Jeddi},pdftitle={Signed colored designs, harmonic transfers and symmetry breaking}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\im}{\operatorname{im}}

\newcommand{\coker}{\operatorname{coker}}

\numberwithin{equation}{section}
\title[Signed colored designs]{Signed Colored Designs, Harmonic Transfers and Symmetry Breaking}
\author{Skander Jeddi}
\date{1 January 2027}
\begin{document}
\begin{abstract}
We investigate constant replication and integral harmonic transfers for signed designs on disjoint colored subsets. Minimal-forbidden cubes generate downset trade lattices in a stable ground range. We prove that harmonic transfer maps inherit full-row-rank torsion exponents, while deficient-image saturation has a group-homological defect, quantified exactly for free color-group actions. We give prime-local orbit certificates for constant replication, transport criteria and an obstruction to pure-intermediate lifting even when counting sufficiency holds for the constant class. A simultaneous digit-packing theorem yields sharp individual-row divisibility thresholds for Young-subgroup invariant designs, with an optimal block-count formula. The rowwise threshold does not guarantee simultaneous solvability. This focused companion uses the explicit stable-basis, harmonic-generation and purity inputs from the published V2 of the colored-inclusion manuscript; the universal equality between actual and counting-compatible constant replication remains open.
\end{abstract}
\maketitle
\tableofcontents
\section{Setup and cited integral inputs}
Let \(V_a\) be the free module on \([n]\)-tuples of disjoint subsets \(S_i\) of sizes \(a_i\), and \(|a|=\sum_i a_i\). For profiles \(d\le m\), the map \(U_{d,m}:V_d\to V_m\) sends a source to the sum of all target tuples containing it, color by color. Its transpose \(D_{m\to d}\) is direct deletion; write \(A(d,m)=D_{m\to d}V_m\). A signed design with demand \(y\) means \(y\in A(d,m)\), with no positivity assumption. The ordinary anchor is \(h=n-|m|\ge\max_i d_i\).

Let \(D=|d|,\ H=n-D,\ c_i=m_i-d_i,\ Q_j=\prod_i\binom{m_i-j_i}{d_i-j_i}\) and \(M_j=(n-|j|)!/(H!\prod_i(d_i-j_i)!)\). Counting extensions gives \(D_{d\to j}y\in Q_j V_j\) for any realized demand. For constant demand \(\lambda\mathbf1\), this gives the lower bound \(\lambda_0=\operatorname{lcm}_{j\le d}Q_j/\gcd(Q_j,M_j)\). All target coefficients one give constant \(\rho=H!/(h!\prod_i c_i!)\). Under the ordinary anchor, the maximal Smith exponent is
\[
 L=\prod_i\operatorname{lcm}_{0\le t\le d_i}\binom{c_i+t}{t}
\]
by the preceding paper~\cite[Theorem 5.1]{coloredv2}; hence \(LV_d\subset A(d,m)\), and the actual least positive constant replication \(\lambda_*\) satisfies \(\lambda_0\mid\lambda_*\mid\gcd(L,\rho)\). No converse to the counting congruences is assumed.

We use the following specific inputs from \cite{coloredv2}, which remain separate from the new deductions here.
\begin{enumerate}
\item In a stable ground \(n\ge2|j|\), the full harmonic kernel at profile \(j\) is generated integrally by products of globally disjoint signed pairs in the colors (Theorem 4.3).
\item For \(n\ge2D\), the compatible integral Bier bases of all grades \(a\le d\) have a basis label \((j,\alpha)\) for each chosen harmonic basis vector at a profile \(j\le a\). Deletion to \(b\le a\) sends that lift to \(\prod_i\binom{a_i-j_i}{b_i-j_i}\) times its lift at \(b\) if \(j\le b\), and to zero otherwise (Theorem 11.1). They and their dual versions commute with arbitrary scalar extension. In the demand basis, the lattice \(B(d,m)=\{y:D_{d\to j}y\in Q_j V_j,\ j\le d\}\) has diagonal weights \(Q_j\) (Proposition 11.2); call \(A(d,m)\otimes\Z_{(p)}=B(d,m)\otimes\Z_{(p)}\) prime-local purity. The singleton expansion is pure by the classical binary diagonalization on frozen-color fibers.
\item With \(E=v_p(L)>0\) and stable source \(n\ge2D\), the mod-\(p\) reductions of the actual kernel modulo \(p^E\) and the projected independent-binary ambient kernel modulo \(p^E\) coincide (\(F_E=G_E\), Theorem 6.1). The projected kernel pairs to zero with every compatible demand by counting duality (Sections 3 and 8).
\item In the two-color stable ordinary-anchor regime define \(s=\max(0,D-h)\) and \(G=\gcd_{\max(0,s-c_1)\le b\le\min(s,c_2)}\binom{s}{b}\). At odd \(p\), including \(n=2D\), actual purity holds exactly when \(p\nmid G\) (Theorem 13.1); the excluded dyadic boundary is not used in the obstruction below.
\end{enumerate}
All arithmetic hypotheses are restated where they are used. The binary deletion diagonal form and stable ground bound are classical \cite{wilson}; all group-homological comparisons, orbit certificates and digit-packing results below are proved in this article. Nonnegative Markov connectivity and the flagged Hemmer setup are outside the scope of this article.

\section{Integral downset trades}\label{sec:v3trades}
Let \(m\) be a profile, \(M=\sum_i m_i\), and assume \(n\ge 2M\). Write \(V_a\) for the integral free module on disjoint tuples of profile \(a\), and \(D_{b\to a}:V_b\to V_a\) for direct deletion. If \(\mathcal J\subseteq [0,m]\) is a coordinatewise downset, put
\[
 K_{\mathcal J}=\bigcap_{a\in\mathcal J}\ker D_{m\to a}.
\]
An elementary cube of type \(b\le m\) is the alternating sum over the two choices in each of \(b_i\) ordered pairs of color \(i\), completed to profile \(m\) by fixed disjoint sets outside all the pairs. It has \(2^{|b|}\) distinct signed terms. A minimal forbidden type is a minimal member of \([0,m]\setminus\mathcal J\).

\begin{theorem}[Integral cube generation]\label{thm:cubegen}
The elementary cubes of minimal forbidden types generate \(K_{\mathcal J}\) over \(\Z\).
\end{theorem}
\begin{proof}
A cube of type \(b\) has zero \(a\)-deletion whenever \(a\not\ge b\): at least one pair is not retained and its two choices cancel. Thus every indicated cube belongs to the kernel. Conversely order all profiles lexicographically in ascending order, and eliminate shadows of a given \(x\in K_{\mathcal J}\) in that order. At profile \(j\), all earlier shadows vanish. Composition of direct deletions is a positive integer multiple of direct deletion, so the \(j\)-shadow is killed by every positive deletion. By the harmonic-generation theorem of \cite[Theorem 4.3]{coloredv2} it is an integral sum of harmonic products of globally disjoint pairs, with \(j_i\) pairs in color \(i\). Each such product extends to an \(m\)-cube since \(n-2|j|\ge M-|j|\). Its \(j\)-shadow is the original product and its earlier shadows are zero. Subtract these cubes to eliminate the current shadow; when \(j\in\mathcal J\) nothing needs subtraction. The last shadow is the vector itself. Every type \(j\notin\mathcal J\) dominates a minimal forbidden \(b\), and expansion of the unselected \(j-b\) pairs expresses its cube as a sum of type-\(b\) cubes with signs.
\end{proof}
The hypothesis $n\ge2M$ suffices for the multicolor proof; it is not asserted sharp. In the binary case with downset $[0,t]$, classical integral null-design generation already holds for $n\ge M+t+1$ (Graver--Jurkat~\cite{graverjurkat}, Graham--Li--Li~\cite{grahamlili}). We do not infer a corresponding sharp threshold for arbitrary colored downsets.

For the downset \(|a|\le t<M\), the minimum forbidden types have total size \(t+1\). The volume of a nonzero trade (sum of its positive coefficients) is at least \(2^t\) and this bound is attained. This is the classical binary trade bound of Frankl--Pach and Hwang~\cite{franklpach,hwang}, applied through the point-color embedding; we include the short argument. Indeed embed disjoint tuples into ordinary \(M\)-subsets of the point-color labels. Every feasible \(t\)-shadow is zero, and an infeasible marginal vanishes automatically. For a nonzero integral vector with all shadows through \(t\) zero, its support contains two distinct subsets (total sum zero). Choose a label in some but not all support sets. Split into containing and noncontaining parts and remove the label in the former. Both nonzero parts have all shadows through \(t-1\) zero, by the containing marginal and subtraction from the total marginal. Induction beginning with the zero-sum bound \(\ell^1\ge2\) gives \(\ell^1\ge2^{t+1}\). The cube attains equality.

\section{Harmonic color transfers and homological saturation defects}\label{sec:v3harmonic}
For each \(a\) of total size \(M\), let \(H_a=\bigcap_{b<a}\ker D_{a\to b}\), and \(W_a\) be the free module on words of \(M\) nonblank positions with color multiplicities \(a\). Let \(T_{i\to j}^{(r)}\) transfer \(r\) positions of color \(i\) to \(j\), summing over choices. This divided-power map preserves harmonicity. To see the precise relation, work in the multiaffine slot model with variables \(X_{i,v}\), including blank color \(0\), one variable per slot. For an ordered system \(\Pi=((u_l,v_l))_{l=1}^M\) of disjoint pairs, define \(s_\Pi:W_a\to H_a\) by replacing color \(i\) at position \(l\) with
\[
 X_{i,u_l}X_{0,v_l}-X_{i,v_l}X_{0,u_l},
\]
multiplying, and filling remaining slots by blanks. Let \(E_\Pi\) extract the terms occupying all \(u_l\) and identify their colors with the word positions. Then \(E_\Pi s_\Pi=1\). Nonblank transfer is coefficient extraction in the substitution \(X_i\mapsto X_i+zX_j\); hence it commutes with \(s_\Pi,E_\Pi\). the harmonic-generation theorem of \cite[Theorem 4.3]{coloredv2} gives \(H_a=\sum_\Pi s_\Pi W_a\).

\begin{theorem}[Harmonic transfer inheritance]\label{thm:harminherit}
Let \(F\) be an integral map of finite direct sums of word modules of total degree \(M\), whose blocks are integral sums of composites of nonblank transfers. Let \(F_H\) be the identical map on harmonic modules when \(n\ge2M\). If \(F\) has full row rank, the exponent of \(\coker F_H\) equals that of \(\coker F\). In general, writing \(K=\operatorname{sat}(\im F)\) and \(S=\sum_\Pi s_\Pi K\),
\[
 \im F_H\subseteq S\subseteq\operatorname{sat}(\im F_H),
 \qquad
 \exp(S/\im F_H)=\exp(K/\im F).
\]
Here saturation is taken in the respective free target modules; the exponent of the zero quotient is one.
\end{theorem}
\begin{proof}
The transfer commutation and pair generation give \(\im F_H=\sum_\Pi s_\Pi\im F\). Thus \(S\) lies in the rational image and multiplication by the local torsion exponent takes \(S\) into \(\im F_H\). Conversely \(E_\Pi\) carries the latter image into \(\im F\) and is a retraction on \(s_\Pi K\). This implies the reverse divisibility. When \(F\) has full row rank, \(K\) is its entire target and \(S\) is the entire harmonic target. For a deficient map \(S\) need not be saturated.
\end{proof}
For instance, on a binary pair of nonblank colors with counts \(a_i,a_j\), transferring \(r\le a_i\) positions \(i\to j\) is the ordinary deletion matrix after freezing other colors. When \(a_i-r\le a_j\) it has full row rank, and Wilson's diagonal form gives exponent
\(\operatorname{lcm}_{0\le s\le a_i-r}\binom{a_i-s}{a_i-r-s}\).
The same exponent holds for its harmonic transfer.

\subsection{Free color groups and the missing saturation}
For \(k\ge2,n\ge2k\), consider the all-one color profile. Form \(C_r=\bigoplus_{|J|=r}V_{\mathbf1_J}\), \(C_0=\Z\), with the differential the signed sum of single deletions, signs from the fixed color order. Denote the top harmonic module by \(H\).
\begin{lemma}
There is an exact sequence \(0\to H\to C_k\to C_{k-1}\to\cdots\to C_1\to\Z\to0\).
\end{lemma}
\begin{proof}
Use the compatible stable basis of the compatible basis theorem of \cite[Theorem 11.1]{coloredv2} on the all-one downset. For a harmonic label of degree \(\mathbf1_J\), deletion kills a compulsory color in \(J\), and otherwise takes the lift to the corresponding lower lift with coefficient one. This splits the complex into Boolean complexes with optional colors \([k]\setminus J\). If the optional set is nonempty, insertion of one fixed optional color (with the sign of its place in the ordered subset) is a contracting homotopy. The only surviving summands are the full \(J=[k]\) labels at the top, exactly \(H\).
\end{proof}
Let a finite group \(G\) act freely on the colors (each nonidentity moves every color). Write \(\chi\) for its permutation sign. Orient subsets for its action on the displayed complex and twist by \(\chi\); the top action is now the ordinary action on tuples and the terminal action is \(\Z_\chi\). All \(C_r\), \(r>0\), are free \(\Z G\)-modules: a stabilizer of an occupied tuple fixes its color at an occupied slot and is trivial, so one may take signed translates of orbit representatives.

\begin{theorem}[Color-group saturation defect]\label{thm:groupdefect}
Let \(I_G H=\sum_{g\in G}(1-g)H\). Then
\[
 \operatorname{sat}(I_GH)/I_GH\simeq H_k(G,\Z_\chi).
\]
The word-module analogue \(\sum_g(1-g)W_{\mathbf1}\) is primitive. Consequently deficient harmonic transfer need not preserve local saturation, at any prime.
\end{theorem}
\begin{proof}
Permutation of colors is a composite of elementary swaps; on all-one words a swap is the two-way transfer composite minus identity (the two resulting assignments are the original and the swapped word). The same formula holds on harmonic tuples. The action on word bases is free, and its orbitwise augmentation lattice is primitive. Thus the local torsion in Theorem~\ref{thm:harminherit} is trivial for the block map with entries \(1-g\). On the harmonic side coinvariants give \(H_G=H/I_G H\). Put \(B=\im(C_k\to C_{k-1})\). The homology exact sequence of \(0\to H\to C_k\to B\to0\) embeds \(H_1(G,B)\) in \(H_G\), with quotient a subgroup of the free abelian module \((C_k)_G\). Repeated dimension shifting along the preceding exact sequence identifies \(H_1(G,B)\) with \(H_k(G,\Z_\chi)\). This group is finite (positive-degree homology of a finite group with finitely generated coefficients is annihilated by \(|G|\), by transfer). It is therefore precisely the torsion of \(H_G\), which is the indicated saturation quotient.
\end{proof}
For regular \(G=C_k\), the periodic resolution with maps \(1-\tau\) and \(1+\cdots+\tau^{k-1}\) gives \(\Z/k\) for odd \(k\) (trivial sign) and \(\Z/2\) for even \(k\) (nontrivial sign, so the maps alternate between multiplication by \(-2\) and zero). This realizes every prime. For regular \(G=C_p^r\) with odd \(p\), or \(p=2,r\ge2\), sign is trivial. The split integral K\"unneth formula shows positive homology is elementary \(p\)-torsion. If its degree-\(j\) rank is \(a_j\), the mod-\(p\) resolution and universal coefficient theorem give \(a_1=r,\ a_j=\binom{j+r-1}{r-1}-a_{j-1}\) for \(j\ge2\). For \(C_2^2\) on four colors this gives degree-four defect \((\Z/2)^2\).

\section{Constant classes: orbit compression and transport}\label{sec:v3constant}
Retain the ordinary-anchor assumptions and write \(D=\sum_i d_i\), \(H=n-D\), \(c=m-d\), \(h=H-\sum_i c_i\). Put
\[
 Q_j=\prod_i\binom{m_i-j_i}{d_i-j_i},\quad
 M_j=\frac{(n-|j|)!}{H!\prod_i(d_i-j_i)!},\quad
 \lambda_0=\operatorname{lcm}_{j\le d}\frac{Q_j}{\gcd(Q_j,M_j)},\quad
 \rho=\frac{H!}{h!\prod_i c_i!}.
\]
Write \(A(d,m)\) for the actual integral row lattice and \(\lambda_*\) for the order of the all-ones class modulo it. As established in the setup,
\(\lambda_0\mid\lambda_*\mid\gcd(L,\rho)\), with \(L\) the exact maximal Smith exponent. The following computation tests the constant itself, rather than assuming purity of the entire lattice.

\begin{theorem}[Prime-to-\(p\) orbit criterion]\label{thm:porbit}
For any \(p\mid L\), let \(E=v_p(L)\) and \(R=\Z/p^E\Z\). Let \(G\le\mathfrak S_n\) have order prime to \(p\). For source and target orbits \(S,T\), let \(b_{ST}\) count sources in \(S\) incident to a fixed target in \(T\). Set \(B_{ST}=|T|b_{ST}\) and \(b_S=|S|\). Then \(v_p(\lambda_*)\) is the smallest \(e\in[0,E]\) for which \(Bz=p^e b\) over \(R\).
\end{theorem}
\begin{proof}
Reduction modulo \(p^E\) loses no order information since \(L\) annihilates the cokernel. Average any lift over the group, dividing by the unit \(|G|\), to obtain a lift with coefficients constant on target orbits. For a fixed source the number \(a_{ST}\) of incident targets in \(T\) obeys \(|S|a_{ST}=|T|b_{ST}\) by double counting. Since \(|S|\) is a unit the compressed system is exactly the invariant lift condition. Conversely any compressed solution gives an actual invariant lift. Over \(R\), use a minimum-valuation pivot, scale its unit part to one and eliminate its row and column; repeat to obtain diagonal pivots \(p^{v_i}\), including \(v_i=E\) for zero rows. Transform the right vector to \(b'\) by identical row operations. The minimum admissible \(e\) is \(\max_i(0,v_i-v_p(b'_i))\), with valuation truncated at \(E\).
\end{proof}
One implementation partitions the ground into prime-power blocks for a prime \(q\ne p\), builds iterated \(q\)-cycle wreath actions, enumerates canonical words by recursively rotating children of each block, and multiplies the recursively determined orbit sizes. This may greatly reduce the matrix but does not assert a polynomial bound in the input profile. The explicit sparse modular solution certificates and verifier described below give the following four results; the untested valuations are fixed by the lower and upper divisibility bounds.
\[
\begin{array}{c|c|c|r|r|r|c}
 n&d&m&L&\lambda_0&\gcd(L,\rho)&\lambda_*\\\hline
12&(3,3)&(4,5)&360&30&60&30\\
16&(4,4)&(6,6)&900&10&60&10\\
16&(4,4)&(5,7)&8400&140&280&140\\
18&(4,4)&(7,7)&19600&700&1400&700
\end{array}
\]
The checks respectively use \(v_2=v_3=1\), \(v_2=1,v_3=0\), \(v_2=2\), and \(v_2=2\) for the actual order. The explicit witness file \texttt{orbit-certificates.json} specifies \(p,q,E,e\), the consecutive block lengths, and the sparse pairs (canonical target word, coefficient \(z_T\) modulo \(p^E\)); omitted coefficients are zero. Here \(0\) denotes a blank and positive digits denote colors. Canonical words use the lexicographically least cyclic rotation of the recursively canonical children on each block. This is the iterated \(q\)-cycle wreath action, of order prime to \(p\). The independent Python verifier \texttt{verify-orbit-certificates.py} requires only these data and the standard library. For each nonzero target entry, it enumerates the source subsets of that word, adds \(|T|z_T\) to their canonical source orbits, and checks each sum against \(p^e|S|\) modulo \(p^E\). It also sums the sizes of all encountered source orbits to verify full coverage of the source profile. No diagonalization or claimed solver output is trusted. The certificates have the following sizes:
\[
\begin{array}{c|c|c|c|c|r|r|r}
 n&d&m&p&p^E&e&\#\text{rows}&\#\text{nonzero }z_T\\\hline
12&(3,3)&(4,5)&2&8&1&152&96\\
12&(3,3)&(4,5)&3&9&1&139&90\\
16&(4,4)&(6,6)&2&4&1&3256&1703\\
16&(4,4)&(6,6)&3&9&0&522&275\\
16&(4,4)&(5,7)&2&16&2&3256&2286\\
18&(4,4)&(7,7)&2&16&2&2020&1316
\end{array}
\]
All six identities were independently verified by direct modular incidence sums. Together with the elementary bounds and Theorem~\ref{thm:porbit}, these certificates prove the stated finite instances, not universal equality.

\subsection{Marked-dimension contraction}
\begin{theorem}\label{thm:markedtransport}
Choose \(0\le b_i\le c_i\) for \(i\ge1\), \(0\le b_0\le h-\max_i d_i\), and write \(B=\sum_{i=0}^k b_i\). On the reduced ground \(n'=n-B\) take \(m'_i=m_i-b_i\). If \(\lambda'\) is attained there, the following integer replication is attained on the original ground:
\[
 \lambda'\frac{(H)_B}{\prod_{i=0}^k b_i!}
            \prod_i\frac{(m_i)_{b_i}}{(c_i)_{b_i}},
\]
where \((x)_r=x(x-1)\cdots(x-r+1)\) and \((x)_0=1\).
\end{theorem}
\begin{proof}
For each marking by disjoint sets \(B_i\) of sizes \(b_i\) choose a reduced signed design on the complement, append \(B_i\) to target color \(i\ge1\), and force \(B_0\) blank. Sum these integral target combinations. A fixed source conflicting with the marking contributes zero; otherwise its complement profile is \(j_i=d_i-|S_i\cap B_i|\). Its replication in the reduced design is \(\lambda' M(n';d,j)/Q_j(d,m')\) by counting extensions. The number of markings of that type does not depend on the source itself. Thus the resulting design is constant. Each reduced design has total coefficient sum \(\lambda' x_d(n')/Q_0(d,m')\), with \(x_d(n)=n!/(H!\prod_i d_i!)\). There are \(n!/(n'!\prod b_i!)\) markings; each original target has \(Q_0(d,m)\) incidences. Divide by \(x_d(n)\) and cancel factorials to obtain the formula. Its integrality follows from the construction.
\end{proof}
Cancellation in \(Q_j/M_j\), writing \(t=d-j\), gives the useful arithmetic formula
\[
 v_p(\lambda_0)=\max_{0\le t\le d}
 \left\{\sum_i[v_p((c_i+t_i)!)-v_p(c_i!)]
 -[v_p((H+|t|)!)-v_p(H!)]\right\}.
\]

\subsection{Simultaneous pure-intermediate lifting}
Localize at \(p\) and assume a stable source \(n\ge2D\). Let \(d\le u\le m\) have certified purity at \(p\). Suppose there is an order of individual binary expansions from \(u\) to \(m\) such that the ground, after removing all other occupied colors at their current sizes, has at least \(m_i+u_i\) slots for nonidentity step \(i\). The ordinary anchor only bounds the original source degrees $d_i$; it need not supply enough spare slots for the larger intermediate source $u_i$. Define
\[
 E_{\rm rem}(u)=\sum_i v_p(L_i(u_i,m_i)),\quad
 L_i(s,t)=\operatorname{lcm}_{0\le r\le s}\binom{t-r}{s-r}.
\]
\begin{lemma}
\(p^{E_{\rm rem}(u)}A(d,u)\subseteq A(d,m)\).
\end{lemma}
\begin{proof}
Binary diagonalization gives a scaled left inverse at each expansion, separately on each frozen-other-colors block. Compose to get \(C U_{u,m}=p^{E_{\rm rem}}I\) over the localization. Since \(U_{u,m}U_{d,u}=(\prod_i\binom{m_i-d_i}{u_i-d_i})U_{d,m}\), multiplication by \(C\) proves the containment without dividing by the possibly nonunit scalar.
\end{proof}
In the common integral stable basis, purity diagonalizes each \(A(d,u)\) with weights \(p^{v_pQ_j(d,u)}\). Hence their transported sum has weights \(p^{w_j}\), where
\(w_j=\min_u(E_{\rm rem}(u)+v_pQ_j(d,u))\).
For coordinates \(\eta_j(a)\) of the constant vector at profile \(a\), direct deletion from \(d\) to \(j\) reads precisely the \(j\)-label coordinates and sends the constant to \(M_j\mathbf1\). Thus \(\eta_j(d)=M_j\eta_j(j)\). The resulting upper bounds are
\[
 v_p(\lambda_*)\le
 \max_j[w_j-v_p M_j-v_p(\eta_j(j))]_+
 \le\max_j[w_j-v_pM_j]_+,
\]
where vector valuation is the minimum over its coordinates, including infinity for zero, and \([x]_+=\max(x,0)\).
For a subset \(I\) of colors with certified pure partial expansion take \(u^I_i=m_i\) on \(I\) and \(u^I_i=d_i\) elsewhere. Frozen other colors give independent feasible blocks, and ordinary anchor guarantees the remaining binary steps. With \(v_i(t)=v_p\binom{c_i+t}{t}\), \(e_i=\max_t v_i(t)\), \(E=\sum_i e_i\), the weights become
\[
 w_j=E-\max_{I\ {\rm certified}}\sum_{i\in I}(e_i-v_i(d_i-j_i)).
\]
Singletons are always certified by binary diagonalization. Any upper bound equalling the counting exponent proves exact constant order, even if the full lattice is impure. \begin{corollary}[Top-two-precision constant order]\label{cor:topconstant}
At the ordinary anchor, with \(n\ge2D\) and \(E=v_p(L)>0\), if \(v_p(\lambda_0)\in\{E-1,E\}\), then \(v_p(\lambda_*)=v_p(\lambda_0)\).
\end{corollary}
\begin{proof}
The case \(E\) follows from the upper bound. For \(E-1\), localize at \(p\) and use the stable top-layer equality \(F_E=G_E\) of \cite[Theorem 6.1]{coloredv2}. At precision \(E\), replace each actual kernel residue by a projected ambient kernel residue modulo \(p\); their difference is divisible by \(p\), so the compatible constant demand scaled by \(p^{E-1}\) annihilates that difference. The compatible constant also annihilates the projected ambient kernel by the counting congruences and annihilator duality. Thus it belongs to the actual row span modulo \(p^E\) and hence to the localized integral row lattice, because \(p^E V_d\subset A(d,m)\). The counting lower bound gives equality. This argument does not imply exactness at \(E-2\).
\end{proof}

\subsection{Cross-target transport and an exact limitation}
For any other ordinary target \(u\) on the same ground, comparable or not, define
\[
 \gamma(u,m)=\sum_i\max_{0\le t\le d_i}
 \left[v_p\binom{m_i-d_i+t}{t}-v_p\binom{u_i-d_i+t}{t}\right]_+ .
\]
Then \(p^{\gamma(u,m)} A(d,u)\subseteq A(d,m)\). Indeed change one target coordinate at a time, all decreases before increases, so the intermediate blank budget is at least that at one of the endpoints. Holding other target boxes fixed leaves a feasible binary ground, and the target-independent binary diagonalization gives exactly the indicated local multiplier; iterate. A certified-pure \(u\) therefore contributes weights \(\gamma(u,m)+v_pQ_j(d,u)\) to the same pointwise minimum.

Here are exact arithmetic bounds from these methods (the marked minimum optimistically grants equality for all smaller problems):
\[
\begin{array}{c|c|c|c|c|c|c|c}
 n&d&m&p&v_p\lambda_0&{\rm singleton}&{\rm cross}&{\rm marked}\\\hline
12&(3,3)&(4,5)&3&1&1&1&1\\
16&(4,4)&(6,6)&2&1&1&1&2\\
16&(4,4)&(6,6)&3&0&1&1&2\\
16&(4,4)&(5,7)&2&2&3&2&3\\
18&(4,4)&(7,7)&2&2&2&2&2
\end{array}
\]
In the fourth example the pure targets with offsets \((1,1),(1,0),(0,3)\), multipliers of respective valuation \(1,2,2\), suffice by evaluating the 25 profile inequalities. The other equalities follow directly from the singleton bound. The third example is a structural obstruction to these methods rather than mere looseness of a coordinate estimate. There \(n=16,d=(4,4),m=(6,6),p=3,H=8\), \(\lambda_0=10\) and purity fails by the cited two-color criterion. Theorem~\ref{thm:porbit} with the explicit mod-$9$ certificate (275 nonzero coefficients; 522 source rows) establishes actual valuation zero. Every proper deletion of \(\mathbf1\) is divisible by \(3\): for \(T=|d-j|\in[1,8]\), its count is \(\binom{8+T}{T}\binom{T}{d_1-j_1,d_2-j_2}\), and adding \(T\) to \(8=3^2-1\) produces a ternary carry. Hence the constant is nonzero and fully harmonic modulo \(3\), regardless of compatible basis. A cross-target multiplier of valuation zero forces each \(c'_i+1\) divisible by \(3\). Since \(c'_1+c'_2\le4\), this means exactly \(u=m\), which is impure. Likewise a remaining-expansion exponent zero requires both \(u_i=m_i\): any smaller \(u_i\ge4\) has \(\binom{6-1}{u_i-1}\) or another binary divisor divisible by \(3\) (for \(u_i=4\), \(\binom64=15\); for \(u_i=5\), \(\binom65=6\)). Thus every certified-pure transport lies in \(3V_d\), and even their sum cannot lift the unit demand. The finite marked choices have optimistic valuation at least two by the factorial formula (checked in the accompanying exact arithmetic). Iterating marked contraction cannot improve the optimistic first-step minimum, since every attainable smaller replication is a multiple of its counting bound. This barrier does not refute constant equality. It isolates the need for collective lifting beyond the pure-intermediate lattices.

\section{Young-orbit divisibility and forced symmetry breaking}\label{sec:v3young}
For an integer vector \(a\ge0\), write \(S_q(a)=\sum_i\lfloor a_i/q\rfloor\) at powers \(q=p^r\) of a fixed prime.
\begin{lemma}[Simultaneous transportation digit packing]\label{lem:pack}
Given nonnegative integer margins \(a,b\) of equal sum \(N\), some transportation table \(X=(x_{ij})\) with these margins satisfies, simultaneously at every \(q=p^r\),
\[
 \sum_{ij}\lfloor x_{ij}/q\rfloor=\min(S_q(a),S_q(b)).
\]
Consequently the minimum valuation over all such tables of the product of row multinomials is \(\sum_{r\ge1}[S_{p^r}(a)-S_{p^r}(b)]_+\).
Also, for \(H\le\sum_j b_j\) a single allocation \(0\le H_j\le b_j,\sum H_j=H\) maximizes every \(S_q((H_j))\) at \(\min(\lfloor H/q\rfloor,S_q(b))\).
\end{lemma}
\begin{proof}
Floor superadditivity gives the upper bounds. Starting with the largest power of \(p\) at most \(N\), put as many chunks of that size into any available table cell as residual row and column capacities allow. At level \(q\), already placed chunks have total \(U\) divisible by \(q\), and they have decreased both residual sums of floors by exactly \(U/q\). Since every row can pair with every column, the new chunks exhaust the smaller of the two residual floor sums. The attained floor maximum persists at subsequent levels, because entries increase and the original upper bound is fixed. Finish at \(q=1\) to fill all margins (the zero case is immediate). Legendre's formula converts the simultaneous maxima to the minimum valuation. For the allocation assertion repeat with one single supply \(H\) and separate capacities \(b_j\).
\end{proof}
In particular the allocation can be carry-free in base \(p\) exactly when \(S_q(b)\ge\lfloor H/q\rfloor\) at every level.

\begin{theorem}[Young-orbit divisibility]\label{thm:youngdiv}
For any feasible \(d\le m\), use \(C=(h,c_1,\ldots,c_k)\) of total \(H\) and a Young subgroup \(Y=\prod_{j=1}^s\mathfrak S_{b_j}\) acting on disjoint blocks of positive sizes summing to \(n\). The valuation of the lcm of row gcds of the incidence matrix compressed to invariant target coefficients and source orbits is exactly
\[
 E_{\rm sym}(p;b;H,C)
 =\sum_{r\ge1}\left[\min\bigl(\lfloor H/p^r\rfloor,S_{p^r}(b)\bigr)-S_{p^r}(C)\right]_+ .
\]
In particular every \(Y\)-invariant \(p\)-local signed design with constant replication \(\lambda\) obeys \(v_p(\lambda)\ge E_{\rm sym}\).
\end{theorem}
\begin{proof}
A source orbit has vacancies \(H_j\le b_j\) in each block. For a fixed source, incident target orbits are indexed precisely by transportation tables with row sums \(H_j\) and column sums \(C_i\) (the entries specify extra color counts or target blanks). The number of targets in each such orbit incident to the source equals \(\prod_j\binom{H_j}{x_{j0},\ldots,x_{jk}}\). The first assertion of Lemma~\ref{lem:pack} therefore computes the exact row gcd valuation. Every vacancy allocation occurs, since the residual slots can be filled by the prescribed source color counts. Its maximal row gcd is computed by the simultaneous allocation assertion of the same lemma, proving the formula. No orbit-size averaging occurs here; the target coefficient is already constant on each orbit.
\end{proof}
The formula is sharp for individual row divisibility, not necessarily for simultaneous row solvability. For fixed \(p\), logarithmically many floor sums give it. If \(S_q(b)\ge\lfloor H/q\rfloor\) at every level where \(\lfloor H/q\rfloor>S_q(C)\), the lower bound is \(v_p(\rho)\), by Legendre. Since uniform weights attain \(\rho\), the actual invariant order then has precisely that valuation. Any improved unrestricted lift must break such a subgroup. If every block is smaller than \(p\), the group order is prime to \(p\); Theorem~\ref{thm:porbit} applies whenever the ordinary anchor holds and there is no extra row obstruction.

\begin{theorem}[Optimal Young block obstruction]\label{thm:youngblocks}
For a prescribed number \(1\le s\le n\) of positive blocks, set
\[
 L_q(n,s)=\max\left(0,\left\lceil\frac{n-s(q-1)}q\right\rceil\right).
\]
There are block sizes realizing \(S_q(b)=L_q(n,s)\) simultaneously at all powers \(q=p^r\). Thus the minimum of \(E_{\rm sym}\) over all such Young subgroups is
\[
 E_{\rm best}(p;n,s;H,C)=
 \sum_{r\ge1}\left[\min\bigl(\lfloor H/p^r\rfloor,L_{p^r}(n,s)\bigr)
 -S_{p^r}(C)\right]_+ .
\]
\end{theorem}
\begin{proof}
The lower bound follows by subtracting at most \(s(q-1)\) total remainders. First allow zero bins and induct on \(n\). Let \(n'=L_p(n,s)\), construct \(z\) for the smaller \(n'\), and distribute \(R=n-pn'\) into \(s\) digits \(0\le u_j<p\). This is possible since \(0\le R\le s(p-1)\). Then \(b_j=pz_j+u_j\) gives \(S_p=n'\), and higher floors equal corresponding floors of \(z\). The identity \(L_{p^{r-1}}(L_p(n,s),s)=L_{p^r}(n,s)\) follows from the integer-subtraction rule for ceilings and \(\lceil\lceil x\rceil/M\rceil=\lceil x/M\rceil\) for positive integers \(M\), with nonpositive values truncated to zero. If \(n\ge s\) and \(n'=0\), all digits can be positive. If \(n'>0\), \(R>s(p-1)-p\), hence \(R\ge(s-1)(p-1)\ge s-1\); give one digit to every zero quotient bin (at most \(s-1\)), and distribute the remainder. This ensures positive blocks without changing any floor. Substitute the simultaneous lower bounds into the monotone expression of Theorem~\ref{thm:youngdiv}.
\end{proof}
This gives the exact necessary block-count threshold, monotone in \(s\), for the rowwise obstruction at any precision. It need not suffice for an invariant design. For \(n=16,d=(4,4),m=(6,6),p=3\), one has \(H=8,C=(4,2,2),v_3(\rho)=1\) and actual order valuation zero by the explicit certificate above. The theorem gives \(E_{\rm best}=1\) for \(s\le6\) and zero thereafter. Thus every unit lift breaks all Young subgroups with at most six blocks. Seven blocks \((5,2,2,2,2,2,1)\) remove the rowwise obstruction; solvability for this seven-block partition is not implied. Eight blocks of size two give a prime-to-three group and hence a known lift by legitimate averaging.

\subsection{Cohomological reformulation and open objectives}
For \(K=\ker(D_{m\to d})\), \(A=\im(D_{m\to d})\), and \(G=\mathfrak S_n\), taking invariants in \(0\to K\to V_m\to A\to0\) gives
\[
 H^1(G,K)\simeq A^G/D(V_m^G)\simeq\Z/(\rho/\lambda_*).
\]
Indeed \(H^1(G,V_m)=0\) by Shapiro's lemma: the permutation module is induced from a finite target stabilizer, with no nonzero homomorphism to \(\Z\). Transitivity gives \(A^G=\Z\lambda_*\mathbf1\) and \(D(V_m^G)=\Z\rho\mathbf1\). This elementary reformulation makes universal counting sufficiency equivalent to the claimed order \(\rho/\lambda_0\) of a specific cyclic cohomology group. It supplies no computation of that group beyond the orders already determined.

Classical binary signed-design results originate in Wilson~\cite{wilson} and Graver--Jurkat~\cite{graverjurkat}. Keevash's colored design framework~\cite{keevash} allows integer-relaxation obstructions beyond counting; the present actual impurity examples are concrete obstructions, but not a counterexample to constant sufficiency. Jolliffe's binary universal-design theory~\cite{jolliffe} does not give the Young-orbit rowwise formula. The local harmonic-transfer theorem is not a classification of Specht cohomology; the universal equality \(\lambda_*=\lambda_0\) at ordinary anchors remains open. The proofs above are integral or use prime-to-\(p\) averaging only. No novelty or priority claim relative to the entire literature is made.

\paragraph{Reproduction of the extension.}
The accompanying public reproduction archive includes the six sparse orbit-lift vectors, their generator, an independent incidence-sum verifier, and the verification transcript. The verifier uses only standard Python and integer arithmetic; it checks every source orbit and the counting and maximal-exponent bounds. No inaccessible computation is required to validate these finite attainability assertions. The analytic claims follow from the proofs above with the stated V2 and classical basis inputs. The modular evaluations certify only the four displayed finite constant-order instances, not universal counting sufficiency.

\section{Disclosure and scope}
This is a distinct, focused continuation of the frozen V2 preprint, not a replacement of it. The cited V2 results are dependencies, not human peer-reviewed inputs; the new arguments are supplied explicitly. AI systems were used in exploration, drafting, exact computation and adversarial checking. This AI-assisted preprint has not undergone independent human peer review or formal kernel verification. No priority claim is made.

\end{document}